\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Sorting random elements of metric lattices},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathcal P}
\newcommand{\FF}{\mathcal F}
\newcommand{\NN}{\mathcal N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\meet}{\wedge}
\newcommand{\join}{\vee}
\newcommand{\bary}{\mathfrak b}
\DeclareMathOperator{\Law}{Law}

\begin{document}
\title[Sorting random elements of metric lattices]{Sorting random elements of metric lattices}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems developed the research and wrote the proofs and source under the contributor's supervision.
OpenAI ChatGPT produced the initial arguments for deterministic and random insertion, the variational formula and the filtration inequalities, including random shifts and majorization.
Anthropic Claude developed the ergodic corollary, the minimality of tails and the endpoint metric, wrote the first manuscript and began the Lean verification.
OpenAI Codex revised the proofs, sharpened the error bounds and extended the Lean verification.
Claude and Codex reviewed the literature.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $M$ be a lattice with a complete metric $d$ such that $d^p$ is submodular on $M\times M$ for some $1\le p<\infty$.
    Insertion sort, with comparisons replaced by joins and meets, turns a word in $M$ into a decreasing word.
    If $M$ is not distributive, the result can depend on the order of the letters.
    We prove a limit theorem for the sorted prefixes of a single sequence.
    Whenever the empirical measures of the prefixes of a sequence converge to $\mu$ in the Wasserstein distance $W_p$, the sorted words converge in $L^p$ to a decreasing map $Q_\mu$ from $(0,1)$ to $M$ which depends only on $\mu$.
    The map $\mu\mapsto Q_\mu$ is a contraction from $W_p$ to $L^p$, commutes with continuous lattice homomorphisms, and generalizes the monotone rearrangement of real random variables.
    For $n$ independent samples of law $\mu$ on an interval $[o,b]$ the expected integral of the $p$-th power of the distance to $Q_\mu$ is at most $d(o,b)^p/\sqrt{2n}$.
    If $d$ comes from a valuation $r$, then the left-continuous version of $Q_\mu$ gives at $\theta$ the largest maximizer of $\mathbb E r(w\wedge X)-\theta r(w)$, where $X$ has law $\mu$.
    Applied to random filtrations, sorting gives the barycenter for a $\mathrm{CAT}(0)$ metric without assuming finite length, and one majorization inequality shows that this barycenter is a contraction for a whole scale of metrics.
    The examples include projections in finite von Neumann algebras.
\end{abstract}

\maketitle

\section{Introduction}

Let $M$ be a lattice.
A comparator replaces two elements $x,y$ by the ordered pair $x\join y$, $x\meet y$.
Insertion sort built from comparators transforms every word $x_1,\dots,x_n$ into a decreasing word.
In a distributive lattice the output is the sequence of lattice order statistics, so the order of the letters does not matter.
In general it does.
Let $A,B,C$ be three lines in a plane $V$, viewed as elements of the lattice of subspaces.
If they are inserted in this order, we obtain $V,C,0$, and the line in the middle is always the last one inserted.

We show that this dependence disappears along the prefixes of a single sequence whose empirical measures converge in $W_p$.
The distinction between prefixes and arbitrary long words with the same letter frequencies is essential.
The only assumption is a compatibility between the metric and the lattice operations.

\subsection*{Setting}
Fix $1\le p<\infty$.
Throughout Sections 1--3, $M$ is a nonempty lattice with a complete metric $d$ such that $c=d^p$ satisfies
\begin{equation}\label{eq:C}
    c(x\meet y,u\meet v)+c(x\join y,u\join v)\le c(x,u)+c(y,v)\qquad(x,y,u,v\in M).
\end{equation}
In other words, $c$ is submodular on the lattice $M\times M$.
We then call $M$ a \emph{submodular metric lattice} of exponent $p$.
Taking $y=v$ we see that both operations are nonexpansive in each variable.
In particular the order is closed.
Here are some examples.
\begin{enumerate}
    \item The real line with $d(x,y)=|x-y|$, for every $p\ge1$, and hence $L^p$ spaces of real functions with the pointwise order.
    \item A lattice with a strictly increasing valuation $r$ for which $\delta(x,y)=r(x\join y)-r(x\meet y)$ is complete, with $p=1$.
    We call it a \emph{rank lattice}.
    The subspaces of a finite-dimensional vector space with $r=\dim$ and the projections of a finite von Neumann algebra with a faithful normal trace are of this type.
    \item Spaces of filtrations of a rank lattice, for every $p\ge1$, see Theorem \ref{th:filt}.
\end{enumerate}

Let $\PP_p(M)$ be the set of Radon probability measures on $M$ with finite $p$-th moment and let $W_p$ be the Wasserstein distance.
A \emph{profile} is an element of $L^p((0,1),M)$, that is a strongly measurable map with finite $p$-th moment, taken modulo null sets.
It is \emph{decreasing} if it has a version with $s\le t\Rightarrow u(s)\ge u(t)$.
For a word $x=(x_1,\dots,x_n)$ let $U_n(x)$ be the profile equal on $((i-1)/n,i/n]$ to the $i$-th letter of the word obtained from $x$ by insertion sort.
Here the letters are inserted in the order $x_1,\dots,x_n$.
A new letter is compared with the entries of the current decreasing word from the largest one down, the join stays and the meet is carried on, and the last carried element is appended at the end.

\begin{theorem}\label{th:main}
    There is a unique map $Q\colon\PP_p(M)\to L^p((0,1),M)$ with the following property.
    If $x_1,x_2,\dots$ is a sequence in $M$ such that $\frac1n\sum_{i\le n}\delta_{x_i}\to\mu$ in $W_p$, then
    $$
        U_n(x_1,\dots,x_n)\to Q_\mu\quad\text{in }L^p .
    $$
    Moreover the following hold.
    \begin{enumerate}
        \item Every $Q_\mu$ is decreasing.
        If $\mu$ is concentrated on a chain, then $Q_\mu$ has law $\mu$.
        \item For all $\mu,\nu\in\PP_p(M)$ we have
        $$
            \int_0^1d(Q_\mu(t),Q_\nu(t))^p\,dt\le W_p(\mu,\nu)^p,
        $$
        with equality if each of $\mu,\nu$ is concentrated on a chain.
        \item Let $T\colon M\to N$ be a continuous lattice homomorphism to a submodular metric lattice of some exponent $p'$, and let $T_*\mu\in\PP_{p'}(N)$.
        Then $Q_{T_*\mu}=T\circ Q_\mu$.
        \item Let $M_1,\dots,M_l$ be submodular metric lattices, let $X_i$ be random elements of $M_i$ with laws $\mu_i\in\PP_{p_i}(M_i)$, defined on one probability space, and let $f\colon M_1\times\dots\times M_l\to(-\infty,\infty]$ be submodular, lower semicontinuous and bounded below.
        Then
        \begin{equation}\label{eq:sub}
            \int_0^1f(Q_{\mu_1}(t),\dots,Q_{\mu_l}(t))\,dt\le\E f(X_1,\dots,X_l).
        \end{equation}
        The same is true if $f$ is real-valued, submodular and continuous with $|f(x)|\le K(1+\sum_id_i(x_i,o_i)^{p_i})$ for some $K$ and $o_i\in M_i$.
    \end{enumerate}
\end{theorem}

Thus $\mu\mapsto(Q_\mu)_*dt$ is a contractive retraction of $\PP_p(M)$ onto the measures concentrated on chains.
For $M=\R$ the profile $Q_\mu$ is the decreasing quantile function, and (2) is the classical formula for $W_p$ on the line.

Convergence of the prefixes cannot be replaced by convergence of the frequencies in a triangular array.
For the three lines above, the words $A^kB^kC^k$ are sorted to $V^kC^k0^k$, while for equal weights $Q_\mu$ equals $V$ on the first half and $0$ on the second.
The distance in $L^1$ is $1/3$ for every $k$.
The next result controls this phenomenon by discrepancies and gives a rate for random words.

\begin{theorem}\label{th:rate}
    Let $o\le b$ in $M$, let $\mu$ be a Radon probability measure on the interval $[o,b]$ and put
    $$
        B=d(o,b)^p,\qquad L=\int d(o,a)^p\,d\mu(a),\qquad U=\int d(a,b)^p\,d\mu(a).
    $$
    \begin{enumerate}
        \item If $X_1,\dots,X_n$ are independent with law $\mu$, then
        $$
            \E\int_0^1d(U_n(X)(t),Q_\mu(t))^p\,dt\le\sqrt{\frac{B\min(L,U)}n}\le\frac B{\sqrt{2n}}.
        $$
        \item If $\mu$ is supported on a finite set $A\subset[o,b]$, then for every word $x\in A^n$
        $$
            \int_0^1d(U_n(x)(t),Q_\mu(t))^p\,dt\le B\Bigl(\frac{\Delta_n}2+\sqrt{2\Delta_n+\tfrac1{2n}}\Bigr),
        $$
        where
        $$
            \Delta_n=\sum_{a\in A}\max_{j\le n}\frac1n\Bigl|\sum_{i\le j}(\ind_{x_i=a}-\mu(a))\Bigr| .
        $$
    \end{enumerate}
\end{theorem}

The order $n^{-1/2}$ in (1) is optimal already for two comparable points.

In a rank lattice the limit can be computed.
The following theorem also shows in which sense $Q_\mu$ is optimal.

\begin{theorem}\label{th:rank}
    Let $M$ be a rank lattice with valuation $r$, let $X$ have law $\mu\in\PP_1(M)$ and put $F(w)=\E r(w\meet X)$.
    \begin{enumerate}
        \item The profile $Q_\mu$ has a version which is left-continuous on $(0,1)$.
        For every $0<\theta<1$ this version satisfies
        \begin{equation}\label{eq:var}
            F(Q_\mu(\theta))-\theta r(Q_\mu(\theta))=\int_\theta^1r(Q_\mu(t))\,dt=\max_{w\in M}\bigl(F(w)-\theta r(w)\bigr),
        \end{equation}
        and $Q_\mu(\theta)$ is the largest maximizer.
        \item Let $L$ be a decreasing profile in $L^1((0,1),M)$ with
        \begin{equation}\label{eq:dom}
            \int_0^1\delta(L(t),w)\,dt\le\E\delta(X,w)\qquad(w\in M).
        \end{equation}
        Then $\int_\theta^1r(L(t))\,dt\ge\int_\theta^1r(Q_\mu(t))\,dt$ for every $\theta\in[0,1]$, with equality for all $\theta$ only if $L=Q_\mu$.
    \end{enumerate}
\end{theorem}

By (2) of Theorem \ref{th:main}, $Q_\mu$ satisfies \eqref{eq:dom}.
Part (2) therefore says that $Q_\mu$ has the smallest tails among all decreasing profiles which are, on average, no farther from any point than $X$.

Our last result concerns random filtrations.
Let $M=[o,b]$ be a rank lattice with a least and a greatest element, normalized by $r(o)=0$, and put $R=r(b)$.
We assume $R>0$.
Let $\FF$ be the set of decreasing maps $F\colon(0,1)\to M$ modulo null sets, extended by $b$ to $(-\infty,0]$ and by $o$ to $(1,\infty)$.
We shall see that two filtrations $F,G$ have a \emph{relative law} $\lambda_{F,G}$, a measure of mass $R$ on $[-1,1]$, determined by
\begin{equation}\label{eq:rel}
    \int(x-a)_+\,d\lambda_{F,G}(x)=\int_\R\bigl[r(F(s+a))-r(F(s+a)\meet G(s))\bigr]\,ds\qquad(a\in\R).
\end{equation}
For subspaces of a finite-dimensional space $\lambda_{F,G}$ is the counting measure of the differences $\alpha_i-\beta_i$, where $\alpha_i$ and $\beta_i$ are the times at which the vectors of a common adapted basis leave $F$ and $G$.
For $1\le p\le\infty$ let $D_p(F,G)$ be the norm of the function $x$ in $L^p(\lambda_{F,G})$.
Let $\lambda_{F,G}^*$ be the decreasing rearrangement of $x$ on $[0,R]$.
For a random filtration $F$ with Radon law $\mu$ and an independent uniform variable $U$ on $(0,1)$ put
$$
    \bary\mu=Q_{\Law F(U)}\in\FF .
$$
Thus we mix all levels of the random filtration and sort them once.

\begin{theorem}\label{th:filt}
    Let $M=[o,b]$ be a rank lattice.
    \begin{enumerate}
        \item All $D_p$, $1\le p\le\infty$, are complete metrics on $\FF$.
        For $p<\infty$ they define the same topology, and $(\FF,D_p)$ is a submodular metric lattice of exponent $p$ for the pointwise operations.
        \item $(\FF,D_2)$ is a $\mathrm{CAT}(0)$ space, and for every Radon probability measure $\mu$ on $\FF$ and every $Z\in\FF$
        \begin{equation}\label{eq:variance}
            \E D_2(Z,F)^2\ge\E D_2(\bary\mu,F)^2+D_2(Z,\bary\mu)^2 .
        \end{equation}
        In particular $\bary\mu$ is the barycenter of $\mu$ for $D_2$.
        \item Let $F,G$ be random filtrations with Radon laws $\mu,\nu$, defined on one probability space.
        Then for $0\le q\le R$
        \begin{equation}\label{eq:maj}
            \int_0^q\lambda^*_{\bary\mu,\bary\nu}(t)\,dt\le\E\int_0^q\lambda^*_{F,G}(t)\,dt,
        \end{equation}
        with equality for $q=R$.
        Consequently
        \begin{equation}\label{eq:contr}
            D_p(\bary\mu,\bary\nu)\le\E D_p(F,G)\qquad(1\le p\le\infty).
        \end{equation}
    \end{enumerate}
\end{theorem}

Here Radon measures on $\FF$ refer to the common topology of the $D_p$ with $p<\infty$.
By (3) the same map $\bary$ is a contraction from $W_1$ for each finite $p$, with the ground metric $D_p$.
The minimization in (2) uses $D_2$.

Section 2 compares words of different lengths, and Section 3 proves Theorems \ref{th:main} and \ref{th:rate}.
There we also give an ergodic theorem (Corollary \ref{cor:ergodic}), show that \eqref{eq:C} is necessary for a contraction which sorts pairs (Proposition \ref{prop:necessary}), and prove that on intervals $Q_\mu$ does not depend on the metric (Proposition \ref{prop:top}).
Sections 4 and 5 are devoted to rank lattices and filtrations.
The common source of all estimates in Theorem \ref{th:filt}(3) is an inequality for random shifts, Proposition \ref{prop:shift}, and as a consequence the metrics $D_p$ share geodesics (Corollary \ref{cor:geod}).

\subsection*{Relation to earlier work}
Insertion sort in distributive lattices was studied by Gerlach \cite{Ge2013}.
Pinelis \cite[Theorem 1.1 and Remark 1.2]{Pi2019} proved that in distributive lattices inequalities for pairs pass to order statistics of any length, and showed by the example of three atoms that this fails in general.
Theorem \ref{th:main} concerns another object, namely the limit of long words.

In a modular lattice of finite length much of Theorems \ref{th:rank} and \ref{th:filt} is known in different language.
The function $F$ in Theorem \ref{th:rank} is then supermodular, and the profile given by its maximizers is the Harder--Narasimhan filtration of Cornut \cite{Co2018}.
His paper also contains the $\mathrm{CAT}(0)$ metric on filtrations and characterizes this filtration as a minimizer.
For vector spaces the ordered differences of weights form a vector distance.
In the building setting its convexity along pairs of geodesics is treated in \cite[\S\S5.2.12--5.2.14]{Co2020}.
There, whenever the partial sums of this distance are continuous convex functions on the product, the corresponding inequalities in \eqref{eq:maj} follow from Jensen's inequality for the product barycenter \cite[Theorem 3.6]{St2005}.
Our argument uses only the lattice and its valuation and also applies when the relative law has a continuous part.
Orthoscheme complexes of modular lattices of finite rank are $\mathrm{CAT}(0)$ by \cite{ChChHiOs2020}, and submodularity is related to convexity on them in \cite{Hi2018}.
For flags in finite-dimensional spaces the subject is close to weighted configurations at infinity of symmetric spaces \cite{KaLeMi2009}.
In a rank lattice $[o,b]$ insertion of a letter is a step of the inductive mean of Sturm in $(\FF,D_2)$, as we explain in Remark \ref{rem:sturm}.
Hence for rank metrics the convergence for independent samples also follows from his law of large numbers \cite{St2005}, once the $\mathrm{CAT}(0)$ property is known.
Theorem \ref{th:main} uses neither valuations nor curvature, applies to individual sequences and covers all exponents.
For comparison, Lim and P\'alfia \cite{LiPa2014} construct deterministic walks to approximate least squares means, and Antezana, Ghiglioni and Stojanoff \cite{AnGhSt2023} treat ergodic translations of compact metrizable abelian groups.

Three texts released shortly before this one contain closely related arguments.
The insertion rule for subspaces and the $\mathrm{CAT}(0)$ metric on flags in a finite setting and its completion appear in \cite[\S\S9.3--9.4, in particular (9.5)]{OAI2026C}.
In \cite[Appendix B]{OAI2026A} the inequality \eqref{eq:C} with $p=2$ and a $\mathrm{CAT}(0)$ metric are proved for certain lattices of presentations, and sorting of a list built from two chains is used in the proof.
The Lean development \cite{AlAn2026} contains completeness and the midpoint inequality for $D_2$ on filtrations of a complete lattice with a continuous valuation, without assuming finite length.
We therefore do not claim the $\mathrm{CAT}(0)$ statement in Theorem \ref{th:filt} as new.
Our proof is short and comes together with the identification of the barycenter.
We have not found Theorems \ref{th:main} and \ref{th:rate}, the last part of Theorem \ref{th:rank}, or \eqref{eq:maj} in this generality in the literature.

\section{Comparing words of different lengths}

Two words of the same length are easy to compare.
If the same sequence of comparators is applied to $x,y\in M^n$, then \eqref{eq:C} bounds the cost after each step by the cost before it, so
\begin{equation}\label{eq:same}
    \int_0^1c(U_n(x)(t),U_n(y)(t))\,dt\le\frac1n\sum_{i=1}^nc(x_i,y_i).
\end{equation}
The difficulty lies in words which are not matched letter by letter.
We interlace the insertions of two words and follow a cost averaged over small shifts.
The source archive includes a partial Lean verification of the lattice identities, the averaging estimate and the summation argument in this section.

\begin{lemma}\label{lem:elem}
    If $x\le y\le z$ then $c(x,y)+c(y,z)\le c(x,z)$.
    If $o\le x\le b$ and $o\le y\le y'\le b$, then
    \begin{equation}\label{eq:diff}
        c(b,y')-c(b,y)\le c(x,y')-c(x,y)\le c(o,y')-c(o,y).
    \end{equation}
    In particular $c(x,y)\le c(o,b)$ on $[o,b]\times[o,b]$.
    The lattice $M$ is modular.
\end{lemma}

\begin{proof}
    The first claim is \eqref{eq:C} for the pairs $(x,z)$ and $(y,y)$.
    For the right inequality in \eqref{eq:diff} apply \eqref{eq:C} to $(o,y')$ and $(x,y)$, for the left one to $(x,y')$ and $(b,y)$.

    Comparing $y$ with each endpoint in \eqref{eq:diff} gives $c(x,y)\le c(x,o)+c(o,y)$ and $c(x,y)\le c(x,b)+c(b,y)$.
    Add the two inequalities and use the first claim.

    Let $x,y\in M$, $m=x\meet y$ and $j=x\join y$.
    By the first claim $c(m,x)+c(x,j)\le c(m,j)$ and $c(m,y)+c(y,j)\le c(m,j)$.
    From \eqref{eq:C} for $(x,m),(y,m)$ and for $(x,j),(y,j)$ we get $c(m,j)\le c(m,x)+c(m,y)$ and $c(m,j)\le c(x,j)+c(y,j)$.
    Adding all four inequalities we see that each is an equality.
    In particular $c(m,x)=c(y,j)$.
    Suppose now that $x\le x'$ have the same meet $m$ and the same join $j$ with $y$.
    Then $c(m,x)=c(y,j)=c(m,x')$ and the first claim gives $c(x,x')=0$, so $x=x'$.
    For $a\le b'$ the elements $a\join(y\meet b')\le(a\join y)\meet b'$ have the same meet and join with $y$.
    Hence they are equal, which is the modular law.
\end{proof}

For the rest of this section fix $o\le b$ and $B=c(o,b)$, and assume that all letters lie in $[o,b]$.
Let $h>0$.
We represent a decreasing word $w_1\ge\dots\ge w_l$ by the function $u$ on $\R$ which equals $b$ on $(-\infty,0]$, $w_i$ on $((i-1)h,ih]$ and $o$ on $(lh,\infty)$.
For the empty word $u$ equals $b$ on $(-\infty,0]$ and $o$ on $(0,\infty)$.
When $a$ is inserted, the element carried past $w_i$ is $a\meet w_i$, because $w_i\le w_{i-1}$.
Therefore insertion acts by
\begin{equation}\label{eq:ins}
    u^+(s)=u(s)\join(a\meet u(s-h)),\qquad u(s)\le u^+(s)\le u(s-h).
\end{equation}
In particular $u^+$ is again decreasing.
Applying \eqref{eq:C} to the pairs $(u(s),v)$ and $(a\meet u(s-h),a\meet v)$ we obtain for every $v\in M$
\begin{equation}\label{eq:step}
    c(u^+(s),v)-c(u(s),v)\le c(a\meet u(s-h),a\meet v)-c(a\meet u(s),a\meet v).
\end{equation}

Let $u,v$ be two such functions, with widths $h$ and $k$.
For $z\in\R$ and $a\in[o,b]$ put
$$
    D(z)=\int_\R c(u(s),v(s-z))\,ds,\qquad H_a(z)=\int_\R c(a\meet u(s),a\meet v(s-z))\,ds .
$$
The integrands vanish outside a bounded interval.
For $\varepsilon>0$ let
$$
    \bar D=\frac1{2\varepsilon}\int_{-\varepsilon}^\varepsilon D(z)\,dz,\qquad \beta_a=\frac{H_a(\varepsilon)-H_a(-\varepsilon)}{2\varepsilon}.
$$

\begin{lemma}\label{lem:avg}
    Put $B_a=c(o,a)$.
    The functions $D$ and $H_a$ are Lipschitz with constants $B$ and $B_a$, respectively, and $D(0)\le\bar D$.
    Insert a letter $a$ into $u$ and put $\omega=-h$, or insert it into $v$ and put $\omega=k$.
    Then
    \begin{equation}\label{eq:avg}
        \bar D^+-\bar D\le\omega\beta_a+\frac{B_a\omega^2}{2\varepsilon}.
    \end{equation}
    For every $a'\in[o,b]$ we have $|\beta_{a'}|\le B_{a'}$ and $|\beta_{a'}^+-\beta_{a'}|\le B_{a'}|\omega|/\varepsilon$.
    Moreover $\beta_{a'}$ cannot increase on insertion into $u$ and cannot decrease on insertion into $v$.
\end{lemma}

\begin{proof}
    Let $x,y,y'$ be step functions with values in $[o,b]$ and finitely many jumps.
    Suppose that $y$ is decreasing and $y(s)\le y'(s)\le y(s-h)$.
    By \eqref{eq:diff} and Lemma \ref{lem:elem},
    $$
        \int_\R[c(x,y')-c(x,y)]\,ds\le\int_\R[c(o,y(s-h))-c(o,y(s))]\,ds\le hB,
    $$
    since the last integral is $h$ times the difference of the limits of $c(o,y)$ at $-\infty$ and $\infty$.
    Using $b$ instead of $o$ gives the lower bound $-hB$.
    This applies to any shift by $h>0$ and, by \eqref{eq:ins}, to an insertion.
    After taking meets with $a'$ the same argument applies on $[o,a']$.
    This proves the Lipschitz bounds and shows that insertion changes $H_{a'}(z)$ by at most $B_{a'}|\omega|$ for each $z$.
    The absolute bounds on the slopes and their changes follow.

    For $z\ge0$ apply \eqref{eq:C} to $(u(t+z),v(t))$ and $(u(t),v(t+z))$.
    Integration gives $2D(0)\le D(z)+D(-z)$, whence $D(0)\le\bar D$.
    To see the sign of the change in $\beta_{a'}$, put $y_\pm=a'\meet v(s\mp\varepsilon)$.
    Since $y_-\le y_+$, \eqref{eq:C} implies that $c(x,y_+)-c(x,y_-)$ is nonincreasing in $x$.
    Inserting into $u$ increases $x=a'\meet u(s)$ in the weak sense.
    Integrating gives $\beta_{a'}^+\le\beta_{a'}$.
    Exchanging $u$ and $v$ replaces $H_{a'}(z)$ by $H_{a'}(-z)$ and reverses the sign of the slope.

    Finally put $v(s-z)$ for $v$ in \eqref{eq:step} and integrate.
    A change of variables for insertion into $u$, and symmetry for insertion into $v$, give
    $$
        D^+(z)-D(z)\le H_a(z+\omega)-H_a(z).
    $$
    Averaging in $z$ gives the oriented integral
    $$
        \bar D^+-\bar D\le\frac1{2\varepsilon}\int_0^\omega
        [H_a(\varepsilon+t)-H_a(-\varepsilon+t)]\,dt .
    $$
    Replacing the integrand by its value at zero changes it by at most $2B_a|t|$, proving \eqref{eq:avg} for either sign of $\omega$.
\end{proof}

We now interlace the two words so that the changes of slope have a favorable sign in summation by parts.
For a law $\mu$ on $[o,b]$ put
$$
    L=\int c(o,a)\,d\mu(a),\qquad U=\int c(a,b)\,d\mu(a).
$$
By Lemma \ref{lem:elem} we have $L+U\le B$.

\begin{proposition}\label{prop:compare}
    Let $\mu$ be a Radon probability measure on $[o,b]$ and let $Y_1,\dots,Y_m$ be independent with law $\mu$.
    Put $h=1/n$, $k=1/m$ and fix $\varepsilon>0$.
    \begin{enumerate}
        \item If $X_1,\dots,X_n$ have law $\mu$ and all $X_i,Y_j$ are independent, then
        $$
            \E\int_0^1c(U_n(X),U_m(Y))\,dt\le\frac{B\varepsilon}2+\frac{(h+k)\min(L,U)}{2\varepsilon}.
        $$
        \item If $\mu$ is carried by a finite set $A$ and $x\in A^n$, then with $\Delta_n$ as in Theorem \ref{th:rate}
        $$
            \E\int_0^1c(U_n(x),U_m(Y))\,dt\le B\Bigl(\frac\varepsilon2+\frac{h+k}{4\varepsilon}
            +\frac{\Delta_n}2\Bigl(1+\frac2\varepsilon\Bigr)\Bigr).
        $$
    \end{enumerate}
\end{proposition}

\begin{proof}
    Start with two empty words.
    Insert letter $i$ of the first word at time $ih$ and letter $j$ of the second at time $jk$, breaking ties in a fixed order.
    Write $a_i,\omega_i$ for the letter and signed width of insertion $i$ in the combined list of length $N=n+m$.
    Write $\beta_{a,i}$ for the slope after $i$ insertions and $\beta_{\mu,i}=\int\beta_{a,i}\,d\mu(a)$.
    The sum $S_i=\sum_{j\le i}\omega_j$ is the width of the second word minus that of the first.
    The word just extended has width equal to the current time, and the other has at most this width.
    Thus $S_i\le0$ on insertion into the first word and $S_i\ge0$ on insertion into the second.
    By Lemma \ref{lem:avg}, $S_i(\beta_{\mu,i}-\beta_{\mu,i-1})\ge0$ in both cases.
    Since $S_N=0$, summation by parts gives
    \begin{equation}\label{eq:parts}
        \sum_{i=1}^N\omega_i\beta_{\mu,i-1}=-\sum_{i=1}^{N-1}S_i(\beta_{\mu,i}-\beta_{\mu,i-1})\le0 .
    \end{equation}

    Initially $D(z)=B|z|$, so $\bar D=B\varepsilon/2$.
    At the end the cost in question is $D(0)\le\bar D$.
    Summing \eqref{eq:avg} gives
    \begin{equation}\label{eq:sum}
        D(0)\le\frac{B\varepsilon}2+\sum_{i=1}^N\omega_i\beta_{a_i,i-1}
        +\frac1{2\varepsilon}\sum_{i=1}^NB_{a_i}\omega_i^2 .
    \end{equation}
    In (1), conditioning on the previous letters replaces $\beta_{a_i,i-1}$ by $\beta_{\mu,i-1}$ in expectation.
    By \eqref{eq:parts} the expected linear term is nonpositive.
    Since $\sum_i\omega_i^2=h+k$, we get the bound in (1) with $L$ in place of $\min(L,U)$.

    Apply the same argument in the order dual, keeping the input order.
    This reverses each sorted word.
    Indeed, for a current word $w_1\ge\dots\ge w_l$ put $w_0=b$ and $w_{l+1}=o$.
    Inserting $a$ into the reversed word in the dual and reversing back gives at position $i$
    $$
        w_{i-1}\meet(a\join w_i)=w_i\join(a\meet w_{i-1})\qquad(1\le i\le l+1)
    $$
    by modularity.
    This is exactly \eqref{eq:ins}, so the assertion follows by induction.
    Simultaneous reflection of the two final profiles preserves the cost.
    This gives the bound with $U$ and proves (1).

    In (2) conditioning still works for the letters $Y_j$.
    Just before inserting $x_l$ write
    $$
        \beta_{x_l}=\beta_\mu+\sum_{a\in A}(\ind_{x_l=a}-\mu(a))\beta_a .
    $$
    The terms with $\beta_\mu$ are controlled by \eqref{eq:parts}.
    For fixed $a$, the partial sums of $h(\ind_{x_l=a}-\mu(a))$ are bounded in absolute value by the corresponding summand $\Delta_{n,a}$ of $\Delta_n$.
    By Lemma \ref{lem:avg}, $|\beta_a|\le B_a$ and the total variation of the successive slopes is at most $2B_a/\varepsilon$, since $\sum_i|\omega_i|=2$.
    Summation by parts in $l$ now gives
    $$
        \E D(0)\le\frac{B\varepsilon}2+
        \Bigl(1+\frac2\varepsilon\Bigr)\sum_{a\in A}B_a\Delta_{n,a}
        +\frac{h^2\sum_{l=1}^nB_{x_l}+kL}{2\varepsilon}.
    $$
    Average this estimate with its dual and use $c(o,a)+c(a,b)\le B$ for each $a$.
\end{proof}

\section{The sorted profile}

\begin{proof}[Proof of Theorems \ref{th:main} and \ref{th:rate}]
    \emph{Laws on an interval.}
    Let $\mu$ be a Radon probability measure on $[o,b]$.
    Take independent rows of independent letters with law $\mu$, the $n$-th row being of length $n$, and let $U_n$ be the sorted $n$-th row.
    By Proposition \ref{prop:compare}(1) with $\varepsilon=\sqrt{h+k}$ the sequence $(U_n)$ is Cauchy in $L^p(\Omega\times(0,1),M)$.
    Let $\widehat U$ be its limit.
    For an independent copy of the whole array we get a limit $\widehat U'$, and the same estimate gives $\widehat U=\widehat U'$ almost everywhere.
    Since $\widehat U$ and $\widehat U'$ are independent as random elements of $L^p((0,1),M)$, they are almost surely equal to one deterministic profile.
    We denote it by $Q_\mu$.
    Let $m\to\infty$ in Proposition \ref{prop:compare}(1).
    Then
    $$
        \E\int_0^1c(U_n(X),Q_\mu)\,dt\le\frac{B\varepsilon}2+\frac{\min(L,U)}{2n\varepsilon}.
    $$
    If $\min(L,U)>0$, choose $\varepsilon^2=\min(L,U)/(nB)$.
    Otherwise let $\varepsilon$ decrease to zero.
    Since $L+U\le B$, this proves Theorem \ref{th:rate}(1).
    In the same way Proposition \ref{prop:compare}(2) with $\varepsilon^2=2\Delta_n+1/(2n)$ gives Theorem \ref{th:rate}(2).
    The profile does not depend on the interval, because the algorithm does not refer to $o$ and $b$.

    \emph{Contraction and extension.}
    Let $\mu,\nu$ have finite supports.
    Both are carried by one interval.
    Sample independent copies of a coupling $(X,Y)$ and pass to the limit in \eqref{eq:same}.
    This gives $\int_0^1c(Q_\mu,Q_\nu)\,dt\le\E c(X,Y)$, hence the inequality in (2) of Theorem \ref{th:main}.
    Finitely supported measures are dense in $\PP_p(M)$.
    We can therefore extend $Q$ to a contraction on $\PP_p(M)$.
    For Radon measures on an interval the extension agrees with the previous definition, since \eqref{eq:same} gives the same contraction estimate there.

    \emph{Convergence for sequences.}
    Assume first that all $x_i$ belong to a finite set $A$, which contains the support of $\mu$.
    For $a\in A$ the sums $\sum_{i\le j}(\ind_{x_i=a}-\mu(a))$ are $o(j)$, so their maximum over $j\le n$ is $o(n)$.
    Thus $\Delta_n\to0$, and the claim follows from Theorem \ref{th:rate}(2).

    In the general case let $\eta>0$ and fix $x_0\in M$.
    There is a map $\pi\colon M\to M$ with finite image whose level sets have $\mu$-null boundaries and for which $\int d(x,\pi(x))^p\,d\mu<\eta^p$.
    Indeed, cover a compact set outside which the integral of $d(x,x_0)^p$ is small by finitely many small balls with null boundaries, make them disjoint, send each piece to the center of its ball and the remaining set to $x_0$.
    The function $x\mapsto d(x,\pi(x))^p$ is continuous outside a $\mu$-null set and bounded by a multiple of $1+d(x,x_0)^p$.
    Hence its averages along $x_1,\dots,x_n$ converge to its integral, and the empirical measures of $\pi(x_i)$ converge to $\pi_*\mu$.
    By \eqref{eq:same}, the finite case and the contraction property,
    $$
        \begin{aligned}
            \limsup_n\|d(U_n(x),Q_\mu)\|_p
            &\le\limsup_n\|d(U_n(x),U_n(\pi x))\|_p\\
            &\quad+\|d(Q_{\pi_*\mu},Q_\mu)\|_p\le2\eta .
        \end{aligned}
    $$
    This proves the convergence.
    It determines $Q$, since for a sequence of independent letters with law $\mu$ the empirical measures converge to $\mu$ in $W_p$ almost surely.

    \emph{Remaining properties.}
    To see that decreasing profiles form a closed subset of $L^p$, pass to a subsequence converging on a set $E$ of full measure.
    Closedness of the order gives a decreasing limit $u$ on $E$.
    On an interior interval with endpoints $\alpha,\gamma$ in $E$, put $g(s)=c(u(s),u(\gamma))$ for $s\in E$ in this interval.
    For $s<t$ there, Lemma \ref{lem:elem} gives
    $$
        c(u(s),u(t))\le g(s)-g(t).
    $$
    Thus $g$ is bounded and decreasing.
    Completeness gives limits of $u$ from the left along $E$ at interior points, independent of the approximating sequence.
    They agree with $u$ on $E$ except possibly at the countably many jumps of $g$.
    A countable exhaustion gives a decreasing left-continuous version on $(0,1)$, as required.
    If $\mu$ is concentrated on a chain, we can take the letters in this chain.
    Sorting then only permutes them, so the law of $U_n(x)$ is the empirical measure and that of $Q_\mu$ is $\mu$.
    If this is true for $\mu$ and $\nu$, then $(Q_\mu,Q_\nu)$ is a coupling of $\mu$ and $\nu$, which gives equality in (2).

    For (3) let $X_1,X_2,\dots$ be independent with law $\mu$.
    We have $U_n(TX)=T\circ U_n(X)$.
    Along a subsequence $U_n(X)\to Q_\mu$ and $U_n(TX)\to Q_{T_*\mu}$ almost everywhere, and $T$ is continuous.

    For (4) take independent copies $X^1,X^2,\dots$ of $(X_1,\dots,X_l)$ and sort each coordinate.
    The same comparators are applied in every coordinate.
    Since $f$ is submodular on the product, a comparator does not increase the sum of $f$ over the entries.
    Therefore
    $$
        \int_0^1f(U_n(X_1^{\cdot})(t),\dots,U_n(X_l^{\cdot})(t))\,dt\le\frac1n\sum_{i=1}^nf(X_1^i,\dots,X_l^i).
    $$
    By the strong law of large numbers the right-hand side converges almost surely to $\E f(X_1,\dots,X_l)$, which may be infinite.
    On the left, almost surely, all sorted words converge in the respective $L^{p_i}$, hence almost everywhere along a subsequence, and Fatou's lemma gives \eqref{eq:sub}.
    Under the growth condition the integrands on the left are uniformly integrable, and we can pass to the limit directly.
\end{proof}

For two points with $d=1$ and equal weights the error in Theorem \ref{th:rate}(1) is $\E|N/n-1/2|$ for a binomial variable $N$, which is of order $n^{-1/2}$.

Theorem \ref{th:main} immediately gives an ergodic theorem.

\begin{corollary}\label{cor:ergodic}
    Let $(X_i)_{i\ge1}$ be a stationary ergodic sequence of random elements of $M$ with law $\mu\in\PP_p(M)$.
    Then $U_n(X_1,\dots,X_n)\to Q_\mu$ in $L^p((0,1),M)$ almost surely, and
    $$
        \E\int_0^1d(U_n(X_1,\dots,X_n),Q_\mu)^p\,dt\to0 .
    $$
\end{corollary}

\begin{proof}
    The measure $\mu$ is concentrated on a separable closed set.
    Birkhoff's theorem applied to countably many bounded continuous functions which determine weak convergence, and to $d(\cdot,x_0)^p$, shows that the empirical measures converge to $\mu$ in $W_p$ almost surely.
    This gives the first claim.
    By \eqref{eq:same} with a constant second word,
    $$
        \int_0^1d(U_n(X_1,\dots,X_n),x_0)^p\,dt\le\frac1n\sum_{i=1}^nd(X_i,x_0)^p .
    $$
    The right-hand sides are uniformly integrable, which gives the second claim.
\end{proof}

The hypothesis \eqref{eq:C} is necessary for a contraction which sorts pairs in the expected way.

\begin{proposition}\label{prop:necessary}
    Let $M$ be a lattice with any metric $d$ and let $p\ge1$.
    Suppose that a map $R$ from the measures $\frac12(\delta_x+\delta_y)$ to profiles satisfies $\int_0^1d(R_\mu,R_\nu)^p\,dt\le W_p(\mu,\nu)^p$, and that $R_\mu$ equals $x\join y$ on $(0,\frac12)$ and $x\meet y$ on $(\frac12,1)$ for $\mu=\frac12(\delta_x+\delta_y)$.
    Then $c=d^p$ satisfies \eqref{eq:C}.
\end{proposition}

\begin{proof}
    Compare $\frac12(\delta_x+\delta_y)$ with $\frac12(\delta_u+\delta_v)$ and couple $x$ with $u$ and $y$ with $v$.
\end{proof}

On order intervals the profile does not depend on the choice of the metric.

\begin{proposition}\label{prop:top}
    Let $d_1,d_2$ be complete metrics on a lattice $M$ satisfying \eqref{eq:C} with exponents $p_1,p_2$.
    Then they define the same topology on every interval $[o,b]$.
    Consequently they define the same profile $Q_\mu$ for every Radon probability measure $\mu$ on $[o,b]$.
\end{proposition}

\begin{proof}
    Let $(x_n)$ be an increasing sequence in $[o,b]$.
    By Lemma \ref{lem:elem} the numbers $c_i(o,x_n)$ increase, are bounded and satisfy $c_i(x_m,x_n)\le c_i(o,x_n)-c_i(o,x_m)$ for $m\le n$.
    Hence $(x_n)$ converges in both metrics, and in both cases the limit is the supremum of the sequence because the order is closed.
    The same is true for decreasing sequences and infima.

    Let $x_n\to x$ in $d_1$.
    From any subsequence choose $(y_j)$ with $\sum_jd_1(y_j,x)<\infty$.
    Put $l_k=\bigwedge_{j\ge k}y_j$ and $u_k=\bigvee_{j\ge k}y_j$, which exist as limits of finite meets and joins.
    Since the operations are nonexpansive in each variable, $d_1(l_k,x)$ and $d_1(u_k,x)$ are at most $\sum_{j\ge k}d_1(y_j,x)$.
    So $(l_k)$ increases to $x$ and $(u_k)$ decreases to $x$, first in $d_1$, then in the order, and hence in $d_2$.
    As $l_k\le y_k\le u_k$, Lemma \ref{lem:elem} gives $c_2(l_k,y_k)\le c_2(l_k,u_k)\to0$, and $y_k\to x$ in $d_2$.
    This proves that the identity is continuous from $d_1$ to $d_2$, and the converse follows by symmetry.
    The last claim is Theorem \ref{th:main}(3) for the identity map of $[o,b]$.
\end{proof}

By Theorem \ref{th:main}(2) and (3), every isometric automorphism $T$ of $M$ satisfies
\begin{equation}\label{eq:dyn}
    \int_0^1d(TQ_\mu(t),Q_\mu(t))^p\,dt\le W_p(T_*\mu,\mu)^p .
\end{equation}
Thus if $\mu$ is invariant, then almost every value of $Q_\mu$ is fixed by $T$.
For amenable groups invariant measures can be replaced by averages over F\o lner sets.

\begin{corollary}\label{cor:amenable}
    Let a discrete amenable group $G$ act on $M$ by isometric lattice automorphisms, and assume that some orbit is bounded.
    Then for every finite $S\subset G$ and $\varepsilon>0$ there is $y\in M$ with $d(sy,y)<\varepsilon$ for all $s\in S$.
    If $G$ is finitely generated and the distances between distinct points of $M$ are bounded away from zero, then $G$ has a fixed point.
\end{corollary}

\begin{proof}
    Let the orbit of $x$ have diameter at most $K$.
    Choose a finite nonempty set $E\subset G$ with $|sE\setminus E|\le\eta|E|$ for $s\in S$, and let $\mu$ be the image of the uniform measure on $E$ under $g\mapsto gx$.
    Then $W_p(s_*\mu,\mu)^p\le\eta K^p$.
    By \eqref{eq:dyn} the integral over $t$ of $\sum_{s\in S}d(sQ_\mu(t),Q_\mu(t))^p$ is at most $|S|\eta K^p$.
    If $\eta$ is small enough, some $y=Q_\mu(t)$ has the required property.
    For the second claim take a finite generating set $S$ and $\varepsilon$ smaller than all distances between distinct points.
\end{proof}

For the lattice of subspaces with the rank metric, fixed subspaces near almost invariant ones exist for all groups, with explicit constants, see \cite{PoRy2026}.
The point of Corollary \ref{cor:amenable} is that it needs only \eqref{eq:C}.

\section{Rank lattices}

In this section $M$ is a rank lattice with valuation $r$, that is
$$
    r(x\join y)+r(x\meet y)=r(x)+r(y),
$$
$r$ is strictly increasing and $\delta(x,y)=r(x\join y)-r(x\meet y)$ is complete.
Put $e(x,y)=r(x)-r(x\meet y)$.
Then $\delta(x,y)=e(x,y)+e(y,x)$ and $\delta(x,y)=|r(x)-r(y)|$ for comparable elements.

\begin{lemma}\label{lem:rank}
    The function $(x,y)\mapsto r(x\meet y)$ is supermodular on $M\times M$ and $e$ is submodular.
    In particular $\delta$ is a metric satisfying \eqref{eq:C} with $p=1$.
    Moreover $e(x,z)\le e(x,y)+e(y,z)$ and $|r(x\meet w)-r(y\meet w)|\le\delta(x,y)$.
\end{lemma}

\begin{proof}
    We have $(x\meet y)\join(x'\meet y')\le(x\join x')\meet(y\join y')$, and the meet of $x\meet y$ and $x'\meet y'$ is $(x\meet x')\meet(y\meet y')$.
    The first claim follows from the valuation identity and monotonicity.
    The triangle inequality for $e$ means that $r(x\meet y)+r(y\meet z)\le r(y)+r(x\meet z)$.
    This follows in the same way, since $(x\meet y)\join(y\meet z)\le y$ and $(x\meet y)\meet(y\meet z)\le x\meet z$.
    The last inequality is $e(x\meet w,y\meet w)\le e(x,y)$ and its symmetric version.
    Indeed $r(x\meet w)-r(x\meet y\meet w)\le r(x)-r(x\meet y)$ by the valuation identity for $x\meet w$ and $x\meet y$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{th:rank}]
    \emph{The upper bound.}
    By Lemma \ref{lem:rank} the function $x\mapsto-r(w\meet x)$ is submodular, continuous and of linear growth.
    Theorem \ref{th:main}(4) gives for every $w\in M$ and $0<\theta<1$
    \begin{equation}\label{eq:upper}
        F(w)\le\int_0^1r(w\meet Q_\mu(t))\,dt\le\theta r(w)+\int_\theta^1r(Q_\mu(t))\,dt .
    \end{equation}

    \emph{Attainment on an interval.}
    Let $\mu$ be concentrated on $[o,b]$ and $r(o)=0$.
    Let $X_1,X_2,\dots$ be independent with law $\mu$.
    Denote by $w_j^k$ the $j$-th entry after $k$ insertions, with $w_j^k=o$ for $j>k$ and $w_0^k=b$.
    By \eqref{eq:ins} and the valuation identity
    $$
        r(w_i^{k+1})-r(w_i^k)=r(X_{k+1}\meet w_{i-1}^k)-r(X_{k+1}\meet w_i^k).
    $$
    We sum over $i>j$ and then over $0\le k<n$.
    Since $X_{k+1}$ is independent of the first $k$ letters, for $j\ge1$ we get
    \begin{equation}\label{eq:balance}
        \frac1n\E\sum_{i>j}r(w_i^n)=\frac1n\sum_{k=1}^{n-1}\E F(w_j^k).
    \end{equation}
    Put $j=\lceil n\theta\rceil$ and let $n\to\infty$ in $L^1(d\theta)$.
    The left side converges to $G(\theta)=\int_\theta^1r(Q_\mu(t))\,dt$ by Theorem \ref{th:rate}(1).
    On the right $w_j^k=U_k(X)(n\theta/k)$, where $U_k(X)$ and $Q_\mu$ are extended by $o$ to $(1,\infty)$.
    By Lemma \ref{lem:rank} the function $F$ is $1$-Lipschitz.
    Replacing $U_k(X)$ by $Q_\mu$ therefore costs in $L^1(d\theta)$ at most
    $$
        \frac1n\sum_{k=1}^{n-1}\frac kn\,\E\int_0^1\delta(U_k(X),Q_\mu)\,dt\to0 .
    $$
    What remains is a Riemann sum of the bounded monotone function $s\mapsto F(Q_\mu(\theta/s))$ on $(0,1)$, where we use a decreasing version of $Q_\mu$.
    Hence for almost every $\theta$
    $$
        G(\theta)=\int_\theta^1F(Q_\mu(\theta/s))\,ds=\theta\int_\theta^1F(Q_\mu(v))\,\frac{dv}{v^2}.
    $$
    Both sides are continuous, so this is true for all $\theta\in(0,1)$.
    Differentiating $G(\theta)/\theta$ in two ways we obtain
    \begin{equation}\label{eq:attain}
        F(Q_\mu(\theta))=\theta r(Q_\mu(\theta))+G(\theta)\qquad\text{for almost every }\theta .
    \end{equation}
    Adding a constant to $r$ does not affect this formula.

    \emph{General laws and versions.}
    Approximate $\mu$ in $W_1$ by finitely supported laws $\mu_n$.
    Then $Q_{\mu_n}\to Q_\mu$ in $L^1$, the functions $G$ converge uniformly, and the functions $F$ converge uniformly by Lemma \ref{lem:rank}.
    Passing to a subsequence which converges almost everywhere we get \eqref{eq:attain} for $\mu$.
    A decreasing version of $Q_\mu$ takes values in a chain, on which $r$ is an isometry.
    Hence it has one-sided limits at each point of $(0,1)$ by completeness, and only countably many jumps.
    We take the left-continuous version.
    By left continuity \eqref{eq:attain} is then true for all $\theta\in(0,1)$, and with \eqref{eq:upper} it gives \eqref{eq:var}.

    Let $w$ be a maximizer for $\theta$.
    Then both inequalities in \eqref{eq:upper} are equalities.
    From the second one $r(w\meet Q_\mu(t))=r(w)$, and so $w\le Q_\mu(t)$, for almost every $t<\theta$.
    Letting $t\uparrow\theta$ we get $w\le Q_\mu(\theta)$.
    This proves (1).

    \emph{Minimal tails.}
    Let $L$ satisfy \eqref{eq:dom}.
    First we show that $\int_0^1r(L)\,dt=\E r(X)$.
    Let $\varepsilon>0$ and let $X'$ be a random element with finitely many values and $\E\delta(X,X')<\varepsilon$.
    If $w$ is the join of the values of $X'$, then $\E e(X,w)\le\E e(X,X')<\varepsilon$, hence
    $$
        r(w)-\int_0^1r(L)\,dt\le\int_0^1\delta(L,w)\,dt\le\E\delta(X,w)=r(w)-\E r(X)+2\E e(X,w).
    $$
    Thus $\int_0^1r(L)\,dt\ge\E r(X)$, and the meet of the values of $X'$ gives the opposite inequality.
    Since $\delta(x,w)=r(x)+r(w)-2r(x\meet w)$, the hypothesis \eqref{eq:dom} now takes the form
    \begin{equation}\label{eq:domin}
        F(w)\le\int_0^1r(w\meet L(t))\,dt\qquad(w\in M).
    \end{equation}
    The right-hand side is at most $\theta r(w)+\int_\theta^1r(L)\,dt$.
    Choosing $w=Q_\mu(\theta)$ and using \eqref{eq:var} we get the required inequality for tails.
    It extends to $\theta\in\{0,1\}$ by continuity.

    Suppose that the tails are equal for all $\theta$.
    Then $r(L(t))=r(Q_\mu(t))$ for almost every $t$, and for $w=Q_\mu(\theta)$ the inequalities above are equalities.
    In particular $r(w\meet L(t))=r(L(t))$, so $L(t)\le Q_\mu(\theta)$, for almost every $t>\theta$.
    Using this for rational $\theta$ and letting $\theta\uparrow t$ we obtain $L(t)\le Q_\mu(t)$ for almost every $t$.
    The ranks are equal and $r$ is strictly increasing, so $L=Q_\mu$.
\end{proof}

The condition \eqref{eq:dom} alone does not determine $L$.
For the uniform law on three lines $A,B,C$ of a plane $V$ it is satisfied by the profile equal to $V$, $A$, $0$ on successive intervals of length $1/3$.
Its tails are larger than those of $Q_\mu$.

If the letters generate a distributive sublattice, sorting is exact.

\begin{proposition}\label{prop:dist}
    Let $M$ be a submodular metric lattice and let $x_1,\dots,x_n$ generate a distributive sublattice.
    Then $Q_\mu=U_n(x_1,\dots,x_n)$ for $\mu=\frac1n\sum_i\delta_{x_i}$.
    In particular this is true if $x_1\ge\dots\ge x_{n-1}$ and $x_n$ is arbitrary.
\end{proposition}

\begin{proof}
    Homomorphisms to the lattice $\{0,1\}$ separate the points of a distributive lattice and commute with sorting.
    A word of zeros and ones is sorted into its decreasing rearrangement.
    Hence sorting the word $x$ repeated $k$ times gives each entry of the sorted word $x$ repeated $k$ times, that is $U_{kn}(x,\dots,x)=U_n(x)$.
    Now let $k\to\infty$ in Theorem \ref{th:main}.
    For the last claim put $a=x_n$ and list the chain in increasing order as $y_1,\dots,y_m$, adjoining the meet and join of all the letters as $y_0,y_{m+1}$.
    By Lemma \ref{lem:elem}, for $0\le i\le j\le m+1$ we have
    $$
        z_{ij}=y_i\join(a\meet y_j)=(y_i\join a)\meet y_j .
    $$
    The first expression shows that joins correspond to coordinatewise maxima of the index pairs, and the second gives meets by coordinatewise minima.
    Thus the $z_{ij}$ form a homomorphic image of a distributive lattice and contain the chain and $a=z_{0,m+1}$.
\end{proof}

\begin{example}\label{ex:vn}
    Let $\NN$ be a von Neumann algebra with a faithful normal tracial state $\tau$, and let $M$ be the lattice of its projections with $r=\tau$.
    The parallelogram law $x\join y-y\sim x-x\meet y$ shows that $\tau$ is a valuation, and it is strictly increasing since $\tau$ is faithful.
    The metric $\delta$ is complete.
    Indeed, let $\sum_j\delta(x_j,x_{j+1})<\infty$ and $u_k=\bigvee_{j\ge k}x_j$.
    By normality $\delta(x_k,u_k)\le\sum_{j\ge k}\delta(x_j,x_{j+1})$, while $\delta(u_k,\bigwedge_iu_i)\to0$.
    So $M$ is a rank lattice with a least and a greatest element.

    If $g\in\NN$ is invertible, then the map sending $x$ to the range projection of $gx$ is a lattice automorphism, because it corresponds to $K\mapsto gK$ on closed subspaces.
    It preserves $\tau$, since the range projection of $gx$ is equivalent to that of $(gx)^*$, which is $x$.
    Hence $Q$ commutes with the action of all invertible elements, not only of unitaries.
\end{example}

\section{Filtrations}

Let $M=[o,b]$ be a rank lattice with $r(o)=0$ and $r(b)=R>0$.
We choose for $F\in\FF$ the left-continuous version on $(0,1)$, put $F(1)=\lim_{s\uparrow1}F(s)$, and extend $F$ by $b$ to $(-\infty,0]$ and by $o$ to $(1,\infty)$.

\begin{lemma}\label{lem:pair}
    For $F,G\in\FF$ there is a unique measure $\pi_{F,G}$ on $[0,1]^2$ with
    $$
        \pi_{F,G}([s,\infty)\times[t,\infty))=r(F(s)\meet G(t))\qquad(s,t\in\R).
    $$
    The image $\lambda_{F,G}$ of $\pi_{F,G}$ under $(x,y)\mapsto x-y$ satisfies \eqref{eq:rel}.
\end{lemma}

\begin{proof}
    The function $H(s,t)=r(F(s)\meet G(t))$ is left-continuous, equals $R$ for $s,t\le0$, vanishes if $s>1$ or $t>1$, and does not change if a negative argument is replaced by zero.
    Let $s<s'$ and $t<t'$.
    The elements $F(s')\meet G(t)$ and $F(s)\meet G(t')$ have the meet $F(s')\meet G(t')$, and their join is at most $F(s)\meet G(t)$.
    The valuation identity gives $H(s',t)+H(s,t')\le H(s,t)+H(s',t')$.
    Hence $H$ is the survival function of a unique measure on $[0,1]^2$ of mass $R$.
    By Fubini's theorem
    $$
        \int(x-y-a)_+\,d\pi_{F,G}=\int_\R\pi_{F,G}\{x\ge s+a,\ y<s\}\,ds=\int_\R e(F(s+a),G(s))\,ds .
    $$
\end{proof}

We denote the common value in \eqref{eq:rel} by $A_a(F,G)$.
A second Fubini argument gives for $1<p<\infty$
\begin{equation}\label{eq:Dp}
    D_p(F,G)^p=\int|x|^p\,d\lambda_{F,G}=p(p-1)\int_0^\infty a^{p-2}\bigl[A_a(F,G)+A_a(G,F)\bigr]\,da,
\end{equation}
while $D_1(F,G)=A_0(F,G)+A_0(G,F)=\int_0^1\delta(F(s),G(s))\,ds$.
We also use the elementary formula
\begin{equation}\label{eq:kyfan}
    \int_0^q\lambda^*_{F,G}(t)\,dt=\min_{a\in\R}\bigl(qa+A_a(F,G)\bigr)\qquad(0\le q\le R).
\end{equation}
The minimum has a representative in $[-1,1]$, namely $a=\lambda^*_{F,G}(q)$ for $0<q<R$, and $1$ and $-1$ for $q=0$ and $q=R$, respectively.
For $q=R$ the value is $\int x\,d\lambda_{F,G}=\int_0^1[r(F)-r(G)]\,ds$.

Let $f,g$ be bounded functions on $[0,R]$ with $f$ and $g$ decreasing.
We write $f\prec g$ if $\int_0^qf\le\int_0^qg$ for $0\le q\le R$, with equality for $q=R$.
By the theorem of Hardy, Littlewood and P\'olya this implies $\int\Phi(f)\le\int\Phi(g)$ for all convex $\Phi$, and $\|f\|_p\le\|g\|_p$ for $1\le p\le\infty$.

\begin{proof}[Proof of Theorem \ref{th:filt}(1)]
    By the triangle inequality for $e$ we have for all $a,a'\in\R$
    $$
        e(F(s+a+a'),G(s))\le e(F(s+a+a'),Z(s+a'))+e(Z(s+a'),G(s)),
    $$
    and therefore $A_{a+a'}(F,G)\le A_a(F,Z)+A_{a'}(Z,G)$.
    Choosing $a,a'$ optimal in \eqref{eq:kyfan} we get
    $$
        \lambda^*_{F,G}\prec\lambda^*_{F,Z}+\lambda^*_{Z,G}.
    $$
    Equality for $q=R$ is clear.
    So $D_p(F,G)\le D_p(F,Z)+D_p(Z,G)$ for $1\le p\le\infty$.
    Symmetry is clear.
    If $D_p(F,G)=0$, then $D_1(F,G)=0$ and $F=G$.

    Since $|x|\le1$ on the support of $\lambda_{F,G}$, H\"older's inequality gives for $p<\infty$
    $$
        R^{1/p-1}D_1\le D_p\le D_1^{1/p}.
    $$
    Moreover $\FF$ is a closed subset of $L^1((0,1),M)$ by the argument in the proof of Theorem \ref{th:main}(1).
    Hence all $D_p$ with $p<\infty$ are complete and define the same topology.
    If $(F_n)$ is a Cauchy sequence for $D_\infty$, it converges to some $F$ in $D_1$.
    By Lemma \ref{lem:rank} the functions $A_a(F_n,F_m)$ converge as $m\to\infty$ for each $a$, so $\lambda_{F_n,F_m}\to\lambda_{F_n,F}$ weakly and $D_\infty(F_n,F)\le\liminf_mD_\infty(F_n,F_m)$.
    This proves completeness for $p=\infty$.

    Pointwise joins and meets of decreasing maps are decreasing.
    By Lemma \ref{lem:rank} each $A_a$ is submodular on $\FF\times\FF$.
    By \eqref{eq:Dp} so is $D_p^p$ for $p<\infty$.
\end{proof}

Let $\mu$ be a Radon probability measure on $\FF$ and let $F$ have law $\mu$.
Approximate $F$ in mean $D_1$ by simple random filtrations.
Their representatives are Cauchy in $L^1(\Omega\times(0,1),M)$, giving a strongly measurable representative and a well-defined Radon law for $F(U)$.
For a pair of filtrations, $A_a$ is continuous in the $D_1$ topology by Lemma \ref{lem:rank}.
Consequently $(F,G)\mapsto\lambda_{F,G}$ is weakly continuous, since on $[-1,1]$ the integrals of the positive parts in \eqref{eq:rel} determine a measure of fixed mass.
We may take $\lambda^*_{F,G}(t)$ jointly measurable for $0<t<R$, by taking the infimum of the rationals $a$ for which $\lambda_{F,G}((a,\infty))\le t$.
Also $D_\infty$ is measurable as the limit of the $D_p$ as $p\to\infty$.
If $\mu=\delta_F$, then $\bary\mu=F$.
Indeed, by Theorem \ref{th:main}(1) the profiles $\bary\mu$ and $F$ are decreasing with the same law on a chain, and $r$ is injective on chains.

\begin{proof}[Proof of Theorem \ref{th:filt}(2)]
    For $F,G\in\FF$ let
    $$
        P(F,G)=\int xy\,d\pi_{F,G}=\int_0^1\int_0^1r(F(s)\meet G(t))\,ds\,dt .
    $$
    Since $F(s)\meet F(t)=F(\max(s,t))$, both $P(F,F)$ and $\int x^2\,d\pi_{F,G}$ are equal to $2\int_0^1s\,r(F(s))\,ds$.
    Therefore
    $$
        D_2(F,G)^2=P(F,F)+P(G,G)-2P(F,G).
    $$
    Put $C=\bary\mu$ and $X=F(U)$.
    We integrate \eqref{eq:upper} for the law of $X$ and $w=Z(s)$ over $s$ and get
    \begin{equation}\label{eq:P}
        \E P(Z,F)\le P(Z,C).
    \end{equation}
    If $Z=C$, then \eqref{eq:P} is an equality, since by \eqref{eq:var}
    $$
        \E r(C(\theta)\meet X)=\theta r(C(\theta))+\int_\theta^1r(C(t))\,dt=\int_0^1r(C(\theta)\meet C(t))\,dt .
    $$
    Hence $\E D_2(C,F)^2=\E P(F,F)-P(C,C)$, and \eqref{eq:P} gives \eqref{eq:variance}.

    Let $F'$ be an independent copy of $F$ and integrate \eqref{eq:variance} over $Z=F'$.
    We obtain $2\E D_2(C,F)^2\le\E D_2(F',F)^2$.
    For $\mu=\frac12(\delta_X+\delta_Y)$ with $X,Y\in\FF$ this means that
    $$
        D_2(C,X)^2+D_2(C,Y)^2\le\tfrac12D_2(X,Y)^2 .
    $$
    With the triangle inequality this forces $D_2(C,X)=D_2(C,Y)=\frac12D_2(X,Y)$.
    So \eqref{eq:variance} becomes the inequality of Bruhat and Tits
    $$
        D_2(Z,C)^2\le\tfrac12D_2(Z,X)^2+\tfrac12D_2(Z,Y)^2-\tfrac14D_2(X,Y)^2 ,
    $$
    which for a complete metric space is equivalent to the $\mathrm{CAT}(0)$ property \cite[Exercise II.1.9(1)(c)]{BrHa1999}.
\end{proof}

For the last part we need to know how the profile changes when copies of the end points are added.

\begin{lemma}\label{lem:ends}
    Let $\mu$ be a Radon probability measure on $M=[o,b]$, let $m_1,m_2\ge0$ and $m=m_1+1+m_2$.
    The profile of $\frac1m(m_1\delta_b+\mu+m_2\delta_o)$, considered on $(0,m)$ after rescaling the parameter, equals $b$ on $(0,m_1)$, $Q_\mu(t-m_1)$ on $(m_1,m_1+1)$ and $o$ on $(m_1+1,m)$.
\end{lemma}

\begin{proof}
    For the parameter $t=m\theta$ the function maximized in \eqref{eq:var}, multiplied by $m$, is $F(w)-(t-m_1)r(w)$ with $F$ defined by $\mu$.
    For $0<t-m_1<1$ the largest maximizer is $Q_\mu(t-m_1)$.
    If $t<m_1$, the function is strictly increasing in $w$ and the maximizer is $b$.
    If $t>m_1+1$, then it is at most $(m_1+1-t)r(w)$, because $F(w)\le r(w)$, and the maximizer is $o$.
\end{proof}

\begin{proposition}\label{prop:shift}
    Let $F,G$ be random filtrations with Radon laws $\mu,\nu$ and $a$ a bounded real random variable, all defined on one probability space.
    Then
    \begin{equation}\label{eq:shift}
        A_{\E a}(\bary\mu,\bary\nu)\le\E A_a(F,G).
    \end{equation}
\end{proposition}

\begin{proof}
    Let $|a|\le K$ and $J=(-K,K+1)$.
    Let $S$ be uniform on $J$ and independent of $(F,G,a)$.
    For fixed $F$ and $a$, the parts of $J$ on which $S+a\le0$ and $S+a>1$ have lengths $K-a$ and $K+a$, respectively.
    There the extension takes the values $b$ and $o$.
    On the remaining interval the argument $S+a$ runs uniformly through $(0,1)$, so the choice of representative does not affect the law.
    Averaging, we see that $|J|\Law(F(S+a))$ is equal to
    $$
        (K-\E a)\delta_b+\Law F(U)+(K+\E a)\delta_o .
    $$
    By Lemma \ref{lem:ends} the profile of $F(S+a)$, with parameter $s\in J$, is $\bary\mu(s+\E a)$.
    In the same way the profile of $G(S)$ is $\bary\nu(s)$.
    We apply \eqref{eq:sub} to the submodular function $e$ and the pair $F(S+a)$, $G(S)$, and multiply by $|J|$.
    This gives
    $$
        \int_Je(\bary\mu(s+\E a),\bary\nu(s))\,ds\le\E\int_Je(F(s+a),G(s))\,ds .
    $$
    The integrands vanish for $s\notin J$, since then $G(s)=b$ or $F(s+a)=o$, and similarly on the left.
\end{proof}

\begin{proof}[Proof of Theorem \ref{th:filt}(3)]
    Let $0\le q\le R$ and $\varepsilon>0$.
    The function $a\mapsto qa+A_a(F,G)$ is continuous.
    Hence we can choose measurably a rational number $a\in[-1,1]$, depending on $F$ and $G$, for which it is within $\varepsilon$ of the minimum in \eqref{eq:kyfan}.
    By \eqref{eq:kyfan} and \eqref{eq:shift}
    $$
        \int_0^q\lambda^*_{\bary\mu,\bary\nu}\,dt\le q\,\E a+A_{\E a}(\bary\mu,\bary\nu)\le\E[qa+A_a(F,G)]\le\E\int_0^q\lambda^*_{F,G}\,dt+\varepsilon .
    $$
    This proves \eqref{eq:maj}.
    For $q=R$ both sides are equal, because \eqref{eq:sub} for $f=\pm r$ gives $\int_0^1r(\bary\mu)\,ds=\E\int_0^1r(F)\,ds$, and the same is true for $\nu$.

    The function $g(t)=\E\lambda^*_{F,G}(t)$ is decreasing and $\lambda^*_{\bary\mu,\bary\nu}\prec g$ by \eqref{eq:maj}.
    Therefore
    $$
        D_p(\bary\mu,\bary\nu)=\|\lambda^*_{\bary\mu,\bary\nu}\|_p\le\|g\|_p\le\E\|\lambda^*_{F,G}\|_p=\E D_p(F,G)
    $$
    by Minkowski's inequality.
\end{proof}

The same argument applies to every norm which is monotone under $\prec$, and gives $\int\Phi\,d\lambda_{\bary\mu,\bary\nu}\le\E\int\Phi\,d\lambda_{F,G}$ for every convex $\Phi$ on $[-1,1]$.

\begin{corollary}\label{cor:geod}
    For $X,Y\in\FF$ and $0\le t\le1$ put $\sigma_t(X,Y)=\bary((1-t)\delta_X+t\delta_Y)$.
    The path $t\mapsto\sigma_t(X,Y)$ is a geodesic of constant speed for all metrics $D_p$, $1\le p\le\infty$, and
    $$
        D_p(\sigma_t(X,Y),\sigma_t(X',Y'))\le(1-t)D_p(X,X')+tD_p(Y,Y').
    $$
\end{corollary}

\begin{proof}
    The last inequality is \eqref{eq:contr} for the obvious coupling.
    A coupling which leaves the largest possible mass in place gives
    $$
        D_p(\sigma_s(X,Y),\sigma_t(X,Y))\le|s-t|D_p(X,Y).
    $$
    As $\sigma_0(X,Y)=X$ and $\sigma_1(X,Y)=Y$, the triangle inequality forces equality.
\end{proof}

\begin{remark}\label{rem:sturm}
    For $x\in M$ let $\hat x\in\FF$ be equal to $x$ on $(0,1]$.
    If $\mu$ is a law on $M$ and $\hat\mu$ is its image under $x\mapsto\hat x$, then $\bary\hat\mu=Q_\mu$.
    By Proposition \ref{prop:dist} the law $\frac1n\sum_{i<n}\delta_{w_i}+\frac1n\delta_x$ with $w_1\ge\dots\ge w_{n-1}$ has as its profile the result of inserting $x$ into $w$.
    Consequently
    $$
        U_n(x_1,\dots,x_n)=\sigma_{1/n}\bigl(U_{n-1}(x_1,\dots,x_{n-1}),\hat x_n\bigr).
    $$
    This is the recursion defining the inductive mean of $\hat x_1,\dots,\hat x_n$ in the space $(\FF,D_2)$, for which Sturm proved the law of large numbers \cite[Theorem 3.4]{St2005}.
    Thus for laws on an interval of a rank lattice Theorem \ref{th:filt}(2) gives another proof of the almost sure convergence of $U_n$.
    Conversely, here the inductive means converge along every sequence with convergent empirical measures.
\end{remark}

\begin{example}
    Let $M$ be the lattice of projections from Example \ref{ex:vn}.
    The spectral projections $F_a(s)=\ind_{[s,\infty)}(a)$ identify $\FF$ with the set of $a\in\NN$ such that $0\le a\le1$, and
    $$
        D_2(a,a')^2=\tau(a^2)+\tau(a'^2)-2\int_0^1\int_0^1\tau\bigl(F_a(s)\meet F_{a'}(t)\bigr)\,ds\,dt .
    $$
    Since $\tau(x\meet y)\le\tau(xy)$ for projections, we have $D_2(a,a')\ge\|a-a'\|_2$, with equality if $a$ and $a'$ commute.
    If $\mu$ is concentrated on a commutative von Neumann subalgebra, then $\bary\mu$ belongs to it by Theorem \ref{th:main}(3) applied to the inclusion.
    There $D_2$ is the $L^2$ distance, and $\bary\mu$ is the usual mean by Theorem \ref{th:filt}(2).
    In general it is a different element.
    For two equally weighted projections $x,y$ we get $\frac12(x\join y+x\meet y)$ instead of $\frac12(x+y)$.
    By Example \ref{ex:vn} and Theorem \ref{th:main}(3) invertible elements of $\NN$ act on $\FF$ by isometries for all $D_p$, and $\bary$ commutes with this action.
    For $\NN=M_n(\mathbb C)$ this is the action of $GL_n(\mathbb C)$ on weighted flags.
\end{example}

\end{document}